\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123B52}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={Christopher D. Long},pdftitle={Singularities and the maximum coin-flipping degree}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}

\newcommand{\cf}{\operatorname{cf}}

\newcommand{\snip}[2]{\href{https://github.com/FlareZ123/sniper/blob/b3d138b4457ef0b08705988cdf72d475b77014d4/problems/coin-flipping-degree/im-results/#1.md}{#2}}
\allowdisplaybreaks
\title{\color{ink}Singularities and the maximum coin-flipping degree}
\author{Christopher D. Long}
\date{11 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $D(m)$ be the largest fixed number of tosses needed to simulate an integer polynomial of degree at most $m$ taking values in $(0,1)$ on the open unit interval. We obtain
$\log_2 D(m)\ge (7/6)m^2-O(m^{3/2})$.
The construction combines a polynomial of Luengo recorded by Orevkov with a Chebyshev digit argument. A transfer theorem explains why the order of a positive local minimum in two variables determines a lower bound in one variable. At the extremal scale we identify the coin-flipping degree up to vanishing relative error from a single conjugate pair of roots. For degree-controlled integral sums of weighted $2k$-th powers bounded by one half, the exact leading constant is $1/k^2$. We also obtain a lower bound on denominators in representations by weighted squares. The unrestricted leading constant remains open.
\end{abstract}

\section{The problem and the bounds}
An unknown $x$-coin produces independent bits of mean $x$. Write
\[
 f(x)=\sum_{j=0}^n a_{n,j} x^j(1-x)^{n-j},\qquad
 b_{n,j}=a_{n,j}/\binom nj .
\]
For $f\in\Z[x]$ and $n\ge\deg f$, expanding $1=x+(1-x)$ shows that the $a_{n,j}$ are integers. The simulation may accept exactly $a_{n,j}$ words among the $\binom nj$ words with $j$ heads. Hence the least fixed length $\cf(f)$ is the least $n$ for which all $b_{n,j}$ belong to $[0,1]$. No auxiliary randomness is supplied. For positive $p$ on $(0,1)$ let $D_+(p)$ denote the least degree of a nonnegative Bernstein representation. Degree elevation preserves nonnegativity. Thus
\[
 \cf(f)=\max\{D_+(f),D_+(1-f)\},\qquad
 D(m)=\max_{\substack{f\in\Z[x],\ \deg f\le m\\0<f<1\text{ on }(0,1)}}\cf(f).
\]
Finiteness follows from the real factorization below and the equivalence of norms on the space of polynomials of bounded degree. We use base-two logarithms except for $\ln$. Write $t(x)=x(1-x)$.

\begin{theorem}\label{main}
As $m\to\infty$,
\[
 \tfrac76 m^2-O(m^{3/2})\le\log_2 D(m)\le 2m^2+O(m\log m).
\]
The lower bound holds for polynomials of exact degree $m$ with both endpoint values zero and maximum at most $1/2$. It also holds for every prescribed pair of binary endpoint values if the maximum restriction is dropped.
\end{theorem}

W\"astlund \cite{w} studied the polynomial model. Occil \cite{mo,supp} asked for degree-only bounds. Boudaoud, Caruso and Roy \cite{bcr} give bounds in terms of degree and coefficient size. After removal of endpoint factors these imply a quadratic upper order for the logarithm, as explained in \cite{github}. Public project notes \cite{github} give lower and upper constants $1$ and $2$, the exact maxima through degree six, and a sharp exponent for weighted squares. We use their digit method and Gaussian resultant argument, with details below. Our earlier draft used a rotation polynomial and convexity in log odds. We retain the convexity argument and replace the example. The improvement comes from the positive sign and order of a real singularity, together with the separate degree budgets of its two inputs.

\section{A transfer from two variables}
\begin{theorem}\label{transfer}
Let $A,B>0$ be fixed. Suppose $F(X,Y)\in\Z[X,Y]$ has support in
$i/A+j/B\le1$ for monomials $X^iY^j$. Suppose near $(0,0)$ it has the form
\begin{equation}\label{normal}
 F(X,Y)=c X^{2h}(1+O(X))+(Y-\phi(X))^2 U(X,Y),
\end{equation}
where $h\ge1$ is an integer, $c>0$, $\phi$ and $U$ are real analytic, $\phi(0)=0$ and $U(0,0)>0$. Then
\[
 \log_2 D(m)\ge \frac{4h}{AB}m^2-O_F(m^{3/2}),
\]
where the implicit constant may also depend on $A,B$. The witnesses have exact degree $m$, vanish at both endpoints and have maximum at most $1/2$. The opposite-endpoint assertion in Theorem~\ref{main} uses an additional property of the particular polynomial in Section~2.1.
\end{theorem}

\begin{proof}
Choose a fixed small square about zero on which $0\le F\le1/2$, with equality to zero only at the origin. We construct $X(x)$ and $Y(x)$ taking values in this square. The first will be extremely small near a simple zero of the second.

\paragraph{Two close algebraic numbers.}
Take $b$ the largest power of two at most $\sqrt m$ and $C(x)=T_b(2x-1)$, where $T_b(\cos\theta)=\cos(b\theta)$. Its leading coefficient is $L=2^{2b-1}$ and its constant term is one for $b\ge 2$. It is irreducible over the rationals. Indeed
$\beta=(1+\cos((b-1)\pi/(2b)))/2$ is a root, and the corresponding primitive $4b$-th root of unity has degree $2b$ and degree two over its real subfield generated by $\beta$. For $b\ge4$, $1/2<\beta<3/4$.

Choose a fixed large integer $s$, and set
\[
 r=b+\lceil\log_4(m+1)\rceil+s,\quad
 d=\lfloor m/B\rfloor-2r,\quad
 \ell=\left\lfloor(\lfloor m/A\rfloor-2s)/b\right\rfloor.
\]
For large $m$ we have $d\ge b$ and $\ell\ge2$. Following \cite{github}, evaluate the $L^{d+1}$ polynomials of degree at most $d$ with digits in $\{0,\ldots,L-1\}$ at $\beta$. The values are distinct because any nonzero integer difference vanishing there would be divisible by the primitive $C$, with leading coefficient divisible by $L$. All values lie in $[0,4(L-1)]$. Two adjacent values give a difference $P$ with
\[
 0<|P(\beta)|\le4L^{-d},\qquad \max_j |[x^j]P|<L .
\]
Put $G=P\pm C$ with the sign chosen so $|G'(\beta)|\ge |C'(\beta)|\ge2b$. On $[1/4,7/8]$ one has $|P''|=O(L)$ by the geometric series and $|C'|=O(b)$, $|C''|=O(b^2)$ by the cosine formula. Thus $G'$ retains its sign and has modulus at least $b$ within $5L^{-d}/b$ of $\beta$. The mean value theorem gives a zero $\alpha$ in that interval. Consequently
\[
 |G'(\alpha)|\ge b,\qquad 0<|C(\alpha)|\le K L^{-d}
\]
for an absolute $K$. The strict inequality holds because $G$ and $C$ have no common root.

\paragraph{Substitution.}
Set $X=t^s C^\ell$ and $Y=t^r G$. Their degrees are at most $m/A,m/B$. Thus each substituted monomial has degree at most $m(i/A+j/B)\le m$. The bounds $|C|\le1$, $|G|\le (d+1)L+1$ and $t\le1/4$ on $[0,1]$ place both in the chosen square for fixed sufficiently large $s$. They have no common zero in the open interval. It follows that $f_0(x)=F(X(x),Y(x))$ is admissible, with degree $M\le m$. Take $f=x^{m-M}f_0$ for exact degree. Both endpoints vanish.

Write $W=Y-\phi(X)$ and $Z=(2K L^{-d})^\ell$, increasing $K$ to at least one. Then
\begin{equation}\label{scale}
 -\log_2 Z=\ell(d(2b-1)-\log_2(2K))=2m^2/(AB)+O(m^{3/2}).
\end{equation}
On $|x-\alpha|\le Z^{1/2}$ we have $|X|\le Z$ by the bound for $C'$ and $Z^{1/2}=o(L^{-d}/b)$. At $\alpha$,
$|Y'|\ge b\,16^{-r}$, while $|X'|\le O(\ell b+1)(2K L^{-d})^{\ell-1}$. Thus $|W'(\alpha)|\ge 2^{-O(\sqrt m)}$. Its second derivative is polynomially bounded throughout this interval by Markov's inequality applied twice to $X,Y$ and the chain rule. Hence $W'$ keeps its sign and is uniformly $(1+o(1))W'(\alpha)$ there. Since $|W(\alpha)|=O(Z)$, there is $a$ with $W(a)=0$ and $|a-\alpha|\le 2^{O(\sqrt m)} Z$.

\paragraph{Forcing a large degree.}
Let $p(u)=e^u/(1+e^u)$, $p(u_0)=a$, and $\tau=2^m Z^h$. For $j=1,2,3$ put $x_j=p(u_0+j\tau)$. These points lie in the preceding interval. Taylor expansion gives
\[
 W(x_j)=(j+o(1))W'(a)t(a)\tau,\qquad
 \frac{f(x_j)}{a^{m-M}U(0,0)W'(a)^2t(a)^2\tau^2}=j^2+o(1).
\]
Indeed $a$ stays away from the endpoints, $m\tau=o(1)$, and the $O(Z^{2h})$ term in \eqref{normal} is negligible because $2^m|W'(a)|\to\infty$.

For any nonnegative representation of degree $n$, the function
$\ln f(p(u))+n\ln(1+e^u)=\ln\sum_j a_{n,j}e^{ju}$ is convex. Its second derivative is a variance. Since $(\ln(1+e^u))''\le1/4$, we obtain
\[
 n\tau^2/4\ge \ln\frac{f(x_2)^2}{f(x_1)f(x_3)}
 \longrightarrow \ln(16/9)>0 .
\]
Now \eqref{scale} gives the claim, even for $D_+(f)$ alone.
\end{proof}

\subsection{A positive singularity of order fourteen}
The following polynomial is $49$ times the example attributed to Ignacio Luengo at the end of Section~5 of Orevkov \cite{orevkov}. Set
\begin{align*}
 F(X,Y)={}&(7X^2-371X^3+7Y-420XY-2160Y^2)^2\\
 &+28(5X^6+8X^4Y+3X^2Y^2+41X^3Y^2+27XY^3)+1944Y^4.
\end{align*}
All monomials satisfy $2i+3j\le12$. The real sign matters here. For
\[
 q(X)=-X^2-7X^3-112X^4-2422X^5-61936X^6-1770790X^7
\]
direct expansion gives
\begin{align*}
 F_Y(X,q(X))&=5386669568 X^8+O(X^9),\\
 F(X,q(X))&=189035532 X^{14}+O(X^{15}).
\end{align*}
Since $F_{YY}(0,0)=98$, the analytic implicit function theorem gives $F_Y(X,\phi(X))=0$ with $\phi=q+O(X^8)$. Moving to $\phi$ changes the second display by $O(X^{16})$. Taylor expansion in $Y$ now gives \eqref{normal} with $U(0,0)=49$. Thus $A=6,B=4,h=7$ yield $28/24=7/6$. This proves the zero-endpoint lower bound of Theorem~\ref{main}. As a check on the order, the discriminant in $Y$ equals
\[
 16947826586234820864 X^{14}
 (2-320X+19317X^2-521360X^3+5312384X^4).
\]
The sign at the stationary point was established separately above.

\subsection{Prescribing opposite endpoints}
The same lower constant holds with $f(0)=0$, $f(1)=1$ and $\deg f=m$. Complementation and reflection then cover all four binary endpoint patterns. The leading coefficient of $F(X,0)$ plays a role here. Write
\[
 B_0=371^2+140=137781,\qquad H=B_0(1-x),\qquad P=x^s C^\ell .
\]
Use the preceding parameters with $A=6,B=4$ and budget $m-13$. Keep $Y=t^rG$. Define
\[
 g(x)=\frac{H^{12}}{B_0}F\left(\frac{P}{H^2},Y\right).
\]
After expansion this is integral. The $X^6$ term becomes $P^6$, and all remaining terms have $i\le5$, leaving a factor $H^{12-2i}/B_0$ with integer coefficients. The term indexed by $(i,j)$ has degree at most $(m-13)(i/6+j/4)+12-2i\le m-1$. We have $g(0)=0$, $g(1)=1$.

To check the sign away from the origin observe that
\[
 F(X,0)=X^4((7-371X)^2+140X^2).
\]
For $|Y|$ sufficiently small, $F(X,Y)>0$ for every real $X$ except the common origin. Indeed, use \eqref{normal} near zero, compactness on a bounded annulus, and the positive constant leading coefficient in $X$ at infinity. Here $P,Y$ have no common interior zero. For the upper bound, the pure $X$ terms other than $P^6$ have absolute sum at most $C_0(1-x)^2x^{4s}$. Choose $s$ so large that this is at most $(1-x)/4$ uniformly, using $\sup (1-x)x^{4s}\to0$. The terms involving $Y$ cost at most $C_1(1-x)^2\|Y\|_\infty$. Increasing $s$ makes $\|Y\|_\infty$ arbitrarily small uniformly for large $m$. Hence $g\le x+(1-x)/2<1$ in the open interval.

On the fixed interior interval containing $\alpha$, the multiplier $x^s/H^2$ in front of $C^\ell$ is bounded with bounded first two derivatives and $H^{12}/B_0$ is bounded away from zero. Thus the estimates from \eqref{scale} onward apply with a fixed constant times $Z$ in the bound on $|X|$. The extra positive prefactor has ratio $1+o(1)$ between the three test points. Padding by $x^{m-\deg g}$ preserves both endpoints and the proof. This gives the opposite-endpoint assertion.

\section{The complex roots that determine the degree}
For $p$ positive in the open interval put
\[
 R(p)=\max\left(\{1\}\cup
 \left\{\frac{u(1-u)}{v^2}:p(u+iv)=0,\quad 0<u<1,\ v>0\right\}\right).
\]
Put $R_f=\max(R(f),R(1-f))$. The one-sided degree is also called the Lorentz degree. Estimates in terms of zero-free regions are classical \cite{erd}. Here the arithmetic forces a single dominant pair on the obstructing side at the extremal scale.

\begin{lemma}\label{factor}
For a polynomial $p$ of degree $d\ge1$ positive on $(0,1)$,
$D_+(p)\le d(3+8R(p))$.
\end{lemma}
\begin{proof}
Products add representation degrees as upper bounds. Real roots give oriented linear factors nonnegative on the interval. Conjugate pairs give factors $Q(x)=(x-u)^2+v^2$. For $u\notin(0,1)$ all degree-two coefficients are nonnegative. For $0<u<1$ put $R_Q=t(u)/v^2$. At $x=j/n$ the normalized degree-$n$ coefficient is
\[
 Q(x)-\frac{t(x)}{n-1}
 =\frac{j(j-1)}{n(n-1)}-2ux+u^2+v^2 .
\]
Reflect to arrange $u\le1/2$. For $n\ge2$ and $n-1\ge 8R_Q$, if $x\le4u$ then $t(x)\le8t(u)$. If $x>4u$ and $j\ge2$, the first term on the right is at least $x^2/2>2ux$. For $j=1$ use $v^2\ge8t(u)/(n-1)\ge2u/n$. This proves the bound. We also have
\begin{equation}\label{sharpfactor}
 D_+(Q)\le\left\lceil 1+R_Q+1/(2|v|)\right\rceil
\end{equation}
since $t(x)\le t(u)+|x-u|$ and $|x-u|/Q(x)\le1/(2|v|)$.
\end{proof}

\paragraph{Interval measure.}
Choose $w+w^{-1}=4z-2$ with $\rho(z)=|w|\ge1$. For $H=a\prod_{i=1}^d(x-z_i)$ define
$M(H)=|a|\prod_i\rho(z_i)$. This measure is multiplicative, is one for $x$ and $1-x$, and is at least one on nonzero Gaussian integer polynomials. We use two facts also used in \cite{github}:
\[
 |x-z|\le\rho(z)\quad(0\le x\le1),\qquad
 M(H)\le 4^d\|H\|_{[0,1]} .
\]
Indeed $4(x-z)=(v-w)(1-1/(vw))$ with $|v|=1$ and $4x=v+2+v^{-1}$. Apply Jensen's polynomial identity on the unit circle to $4^d v^d H((v+2+v^{-1})/4)$, with leading coefficient $a$ and paired roots $w_i,w_i^{-1}$. Also for $s\ge1$ arbitrary complex points,
\begin{equation}\label{vand}
 \prod_{i<j}|z_i-z_j|\le 2^{-(s-1)^2}s^{s/2}\prod_{i=1}^s\rho(z_i)^{s-1}.
\end{equation}
Use Hadamard's bound on the determinant with columns $T_k(2z_i-1)$, $0\le k<s$. The entries have modulus at most $\rho(z_i)^k$ and the product of leading coefficients is $2^{(s-1)^2}$.

\begin{lemma}\label{joint}
For $p=f$ or $1-f$ in the definition of $D(m)$, choose one or two distinct conjugate pairs $u_i\pm iv_i$ with $v_i>0$. Then
\[
 \sum_i\log_2(1/v_i^2)\le 2m^2+O(m\log(m+1)).
\]
For a single pair of multiplicity at least two the upper bound improves to $m^2/2+O(m\log(m+1))$.
\end{lemma}
\begin{proof}
Take $S$ to be the product of the distinct primitive irreducible factors over $\Z$ and let $d=\deg S$. We have $h=\log_2 M(S)\le2m$. In the nonzero integer discriminant of $S$, retain the factors $4v_i^2$, bound the other distances touching any selected root by $2\rho(z_j)\rho(z_k)$, and use \eqref{vand} squared for the remaining $d-O(1)$ roots (empty product one). Only $O(d)$ distances touch the selected roots. Each $\rho$ occurs with exponent at most $2d-2$, so
\[
 1\le|\operatorname{disc} S|
 \le \left(\prod_i v_i^2\right)2^{(2d-2)h-2d^2+O(d\log(d+1))}.
\]
Now $4dm-2d^2\le2m^2$. For a repeated pair take just its primitive irreducible factor as $S$. Its square divides $p$, so $h\le m$ and $2dm-2d^2\le m^2/2$.
\end{proof}

Lemmas~\ref{factor} and \ref{joint} prove the remaining bound of Theorem~\ref{main}. We next compare the actual degree with the root expression, including its leading multiplicative factor.

\begin{theorem}\label{roots}
Fix $0<\epsilon<1/6$. Uniformly for $R_f\ge 2^{(1+\epsilon)m^2}$,
\[
 \cf(f)=R_f\left(1+O(2^{-\epsilon m^2/32})\right).
\]
In particular $D(m)=(1+O(2^{-c m^2}))\max_f R_f$ for an absolute $c>0$ with the same admissibility conditions as for $D(m)$.
\end{theorem}
\begin{proof}
Consider a side $p$ with $R=R(p)\ge 2^{(1+\epsilon/2)m^2}$ and let $u+iv$ realize it. By Lemma~\ref{joint} this pair is simple, and every other nonreal pair has imaginary part of modulus at least $2^{-(1-\epsilon/3)m^2/2}$ for large $m$. Every root different from zero has modulus at least $4^{-m}$, since stripping powers of $x$ leaves an integer with nonzero constant term and measure at most $4^m$. In its root product at zero bound all other distances by $\rho$. The same applies at one. In particular $v^2\le1/(4R)$ implies $u,1-u\ge 4^{-m}/2$ for large $m$. Thus $t(u)\ge2^{-O(m)}$ and every other root, except the conjugate, is at distance at least
$\delta=2^{-(1-\epsilon/4)m^2/2}$ from $u$. Real roots lie outside the open interval. Put $\eta=2^{-\epsilon m^2/32}$. By \eqref{sharpfactor} and Lemma~\ref{factor},
\[
 D_+(p)\le R+O(1+1/v+m/\delta^2)=R(1+o(\eta)).
\]

For the reverse inequality set $n=\lfloor(1-\eta)R\rfloor$, let $j$ be nearest to $nu$, and $x=j/n$. Write $p(y)=Q(y)H(y)$ for the selected quadratic. Denote extraction of normalized coefficient $j$ at degree $n$ by $\mathcal L$. For $\mu_l=\mathcal L((y-x)^l)$,
\[
 \binom nl\mu_l=[z^l](1+(1-x)z)^j(1-xz)^{n-j}.
\]
This follows by extracting the coefficient of $(1+z(y-x))^n$ in the Bernstein basis. Hence $\mu_0=1,\mu_1=0,\mu_2=-t(x)/(n-1)$. On $|z|=1/\sqrt n$ linear terms in the logarithm cancel and the product has modulus $O(1)$. Cauchy's bound gives $|\mu_l|\le(Cm/\sqrt n)^l$ for $1\le l\le m$.

In the expansion $H(y)/H(x)=\sum h_l(y-x)^l$ we have $h_0=1$ and $|h_l|\le(2m/\delta)^l$ by multiplying linear factors. Consequently
\[
 \frac{\mathcal L(p)}{H(x)}
 =Q(x)-\frac{t(x)}{n-1}
 +O\left(\frac{m^4}{n^{3/2}\delta}\right).
\]
Indeed each $1\le l\le\deg H$ contributes $h_l(Q(x)\mu_l+2(x-u)\mu_{l+1}+\mu_{l+2})$, where $Q(x)=O(1/n)$ and $|x-u|\le1/(2n)$. The resulting geometric ratio is at most $Cm^2/(\delta\sqrt n)=o(1)$. Explicitly,
\[
 Q(x)-\frac{t(x)}{n-1}
 =v^2\left(1-\frac{R}{n-1}\right)+O(n^{-2})
 =-(1+o(1))\eta v^2.
\]
Here the rounding error is negligible since $t(u)\ge2^{-O(m)}$. The remaining error divided by $\eta v^2$ is at most $2^{O(m)}/(\eta\delta\sqrt n)=o(1)$ because $\delta\sqrt n\ge 2^{3\epsilon m^2/8-O(1)}$. As $H(x)>0$, this coefficient is negative, proving $D_+(p)>n$.

Any side below the threshold is negligible by Lemma~\ref{factor}. Taking the larger side proves the first assertion. Theorem~\ref{main} and Lemma~\ref{factor} force the threshold for a maximizer of $\cf$ and hence also for a maximizer of $R_f$ for large $m$. Comparing both gives the second assertion.
\end{proof}
\section{Exact constants for integral weighted powers}
Let $k\ge1$ be a fixed integer. Let $D_k(m)$ be the maximum of $\cf(p)$ over integer polynomials $p$ with $0<p\le1/2$ on $(0,1)$ and a finite representation
\begin{equation}\label{powers}
 K p=\sum_i x^{a_i}(1-x)^{b_i} A_i(x)^{2k},\qquad
 a_i+b_i+2k\deg A_i\le m
\end{equation}
with $K=1$, $a_i,b_i$ nonnegative integers and $0\ne A_i\in\Z[x]$. Allowing $K$ to vary measures the cost of clearing denominators. Each term must obey the degree budget, even if there are cancellations at higher degrees.

\begin{theorem}\label{powerthm}
For every fixed integer $k\ge1$,
\[
 \log_2 D_k(m)=m^2/k^2+O_k(m^{3/2}).
\]
More generally, fix $L\ge0$. If $1\le K\le2^{Lm}$ is an integer in \eqref{powers} and $p\in\Z[x]$ has $\deg p\le m$ and $0<p<1$ on $(0,1)$, then
\[
 \log_2 D_+(p)\le\frac{m^2+m\log_2 K}{k^2}+O_{k,L}(m\log(m+1)).
\]
For $p\le1/2$ the bound also holds for $\cf(p)$.
\end{theorem}

The $k=1$, $K=1$ result is from \cite{github}. For larger $k$ a lower bound on the function value alone loses a factor of $k$ in the exponent. At a complex zero the vanishing sum instead forces all the components to be small on the real line.

\begin{lemma}[Gaussian estimate from \cite{github}]\label{gauss}
For a nonconstant $H\in\Z[i][x]$ without zeros on $[0,1]$, let $h=\log_2 M(H)$ and $r_*$ be the largest irreducible factor degree over $\mathbb Q(i)$. Then for $x\in[0,1]$,
\[
 -\log_2|H(x)|\le 2r_*h-2r_*^2+O(\deg H\log(\deg H+1)).
\]
\end{lemma}
\begin{proof}
We include the argument for clarity. For any $s$ complex numbers one has
\[
 \prod_{j,l=1}^s|z_j-\overline{z_l}|\le4^{-s^2}\prod_{j=1}^s\rho(z_j)^{2s}.
\]
Indeed write $a_j=1/w_j$ as in the definition of $\rho$. Then the normalized factor $4|z_j-\overline{z_l}|/(\rho_j\rho_l)$ equals
$|a_j-\overline{a_l}|\,|1-a_j\overline{a_l}|$, with $\rho_j=\rho(z_j)$. The first modulus is at most $|1-a_ja_l|$ since the difference of squares is $(1-|a_j|^2)(1-|a_l|^2)$. For $|a_j|<1$ the logarithm (natural base) of the resulting upper product is
$-2\sum_{\nu\ge1}(\Re\sum_j a_j^\nu)^2/\nu\le0$ by expansion. Radial continuity gives the boundary case.

Take a primitive irreducible factor $P=c\prod_{j=1}^r (x-z_j)$, ordering by increasing distance $d_j=|x-z_j|$. If $P$ is not associated to its coefficient conjugate, their resultant has modulus at least one. In its root product the first row is bounded by $2^r|P(x)|/|c|$ and the rest of the first column by $2^{r-1}\prod_{j>1}\rho_j$, by the triangle inequality. The remaining square satisfies the preceding product bound. Including $|c|^{2r}$ gives
\[
 1\le 2^{2r-1-2(r-1)^2}|P(x)| M(P)^{2r-1}.
\]
Otherwise $P$ is real up to a Gaussian unit, since association by $\pm i$ under conjugation would give a common divisor $1+i$ of the coefficients. With $h_P=\log_2 M(P)$ we have $h_P\ge r-1-O(\log(r+1))$ by \eqref{vand} on the discriminant for $r\ge2$. If $z_1$ is real, it lies beyond an endpoint $e$, so $1\le|P(e)|\le2^r|P(x)|$. If it is nonreal choose $z_2=\bar z_1$. The squared distances touching this pair have product at most
\[
 2^{4r-6}d_1^2\prod_{j>2}d_j^4
 \le 2^{4r-6}\frac{|P(x)|}{|c|}\prod_{j>2}\rho_j^3 .
\]
Apply \eqref{vand} to the remaining roots and include $|c|^{2r-2}$ in the discriminant, taking the remaining product to be one for $r=2$. In all cases
$-\log_2|P(x)|\le2r h_P-2r^2+O(r\log(r+1))$.
Sum with multiplicities, using $h_P\ge0$, retaining at least one negative square of size $2r_*^2$ in magnitude. The content has modulus at least one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{powerthm}]
For the lower bound use $A=B=2k$ in the digit construction, with $s$ fixed sufficiently large that $|X|,|Y|\le1/2$. Put $p=x^{m-M}(X^{2k}+Y^{2k})$, with $M$ the degree of the sum. The leading coefficients of the even powers are positive so the individual degrees after padding are at most $m$. At $a=\alpha$ take $\tau=2^m Z$. At the same three points as before,
\[
 \frac{p(x_j)}{a^{m-M}(Y'(a)t(a)\tau)^{2k}}=j^{2k}+o(1).
\]
The convexity argument gives a positive limit $k\ln(16/9)$ on the right of the degree inequality. Equation~\eqref{scale} gives $\log_2 D_+(p)\ge m^2/k^2-O_k(m^{3/2})$.

For the upper bound absorb multiples of $2k$ in the weights into the $A_i$. Then remove from all $A_i$ the largest common powers of $x$ and $1-x$, writing
\[
 Kp=W\sum_i w_i B_i^{2k},\quad W=x^a(1-x)^b,\quad
 w_i=x^{c_i}(1-x)^{d_i},\qquad 0\le c_i,d_i<2k.
\]
The $B_i$ have no common zero on the closed interval, by construction at the endpoints and positivity elsewhere. Let $d=\max_i\deg B_i\le(m-a-b)/(2k)$. Choose any $B_i$ as $B$. At each of its at most $d$ distinct interval zeros select a component nonzero there. A combination $C$ of these selected components with coefficients in $\{0,\dots,d\}$ avoids zero at all those points. Each point excludes at most $1/(d+1)$ of the grid by solving for one coordinate. Use $C=0$ if there are no such points. Hence $H=B+iC$ never vanishes on $[0,1]$ and
\[
 |H(x)|\le(1+d^2)\max_i |B_i(x)|,\qquad
 Wt^{2k-1}|H|^{2k}\le(1+d^2)^{2k}K p .
\]
The polynomial $Wt^{2k-1}(H\overline H)^k$ has degree at most $m+4k-2$, where the bar conjugates coefficients. Its measure is $M(H)^{2k}$. Thus
\[
 h=\log_2 M(H)\le m/k+(\log_2 K)/(2k)+O_k(\log(m+1)).
\]
In Lemma~\ref{gauss} substitute this upper bound for $h$. The resulting quadratic in $r_*$ is increasing up to $m/(2k)$, taking the error allowance positive. The constant case is immediate. We obtain uniformly on the interval
\begin{equation}\label{Bbound}
 -\log_2\max_i|B_i(x)|\le
 (m^2+m\log_2 K)/(2k^2)+O_k(m\log(m+1)).
\end{equation}

It remains to pass from components to a root. Here constants may depend on $k,L$. Each original summand is a nonzero integer polynomial of norm at most $K$ and at least $4^{-m}$ by the measure inequality. By Markov's derivative inequality its integral is at least its norm times $c/m^2$. Thus the number of summands is at most $2^{O(m)}$. Also $M(B_i)^{2k}\le4^m K$. Since $|z_j|\le\rho(z_j)$, the monomial coefficient norm of any polynomial $J$ is at most $2^{\deg J}M(J)$. Consequently all $B_i,w_i$ and their derivatives have modulus at most $2^{O(m)}$ on $|z|\le2$.

Consider a root $z=x+iy$ of $p$ with $0<x<1$, $0<y<4^{-m}/2$. Larger $y$ give $\log_2 R_Q\le O(m)$. The endpoint separation used in Theorem~\ref{roots} gives $x,1-x\ge4^{-m}/2$, so each $w_i(x)\ge2^{-O(m)}$. Put $U=\max_i|B_i(x)|>0$. Divide out $W$ and compare the sum at $x$ with its zero value at $z$. Integrating the derivative of each term along the segment yields
\[
 2^{-O(m)} U^{2k}\le\sum_i w_i(x) B_i(x)^{2k}
 \le 2^{O(m)} y\big(U+2^{O(m)}y\big)^{2k-1}.
\]
For the term with $w_i'$ use the uniform bound on one factor $B_i$. Whether or not $U$ exceeds the second term in parentheses, this implies $U\le 2^{O(m)}y$. Equation~\eqref{Bbound} now bounds $\log_2(1/y^2)$ as required. Lemma~\ref{factor} finishes the one-sided estimate. For $p\le1/2$, the complement is at least $1/2$ and has derivative bounded by $2^{O(m)}$ on the same disk, so any such complementary root has $y\ge2^{-O(m)}$.
\end{proof}

\begin{corollary}
For the witnesses constructed in Section~2.1 by Theorem~\ref{transfer}, every representation \eqref{powers} with $k=1$ has
$\log_2 K\ge m/6-O(\sqrt m)$. In particular, a representation by degree-controlled weighted squares of rational polynomials with common coefficient denominator $q$ requires
$\log_2 q\ge m/12-O(\sqrt m)$.
\end{corollary}
\begin{proof}
Use the lower bound for $D_+(f)$ itself and Theorem~\ref{powerthm} with $L=1$, the result being automatic for $K>2^m$. Clearing denominators gives $K=q^2$.
\end{proof}

\section{What remains open}
Orevkov's Proposition~5.2 gives the same ratio $7/6$ for plane curve singularities. Our substitution needs both the real sign and integer polynomials of controlled range. An improvement by Theorem~\ref{transfer} would require a higher ratio for a positive real germ with rational coefficients, after clearing denominators. Conversely, an upper bound for this geometric construction alone would leave general integer polynomials untreated. By Theorem~\ref{roots} the unrestricted problem is equivalent at this scale to optimizing the distance of a nonreal root from the open interval, with the weight $u(1-u)$. Neither existence nor the exact value of the unrestricted limit follows from the present arguments.

\paragraph{Disclosure.} OpenAI ChatGPT and Codex assisted with mathematical development, writing and review. The text is primarily AI-generated. Human understanding covers the statements and results. Independent review of the proofs is pending.

\end{document}